\documentclass[10pt,a4paper,leqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=26mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,microtype,needspace,array,tabularx,graphicx}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\hypersetup{pdfauthor={Eren Ercan}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}

\newcommand{\tr}{\operatorname{tr}}

\newcommand{\rank}{\operatorname{rank}}
\newcommand{\diag}{\operatorname{diag}}

\newcommand{\tp}{^{\mathsf T}}
\newcommand{\norm}[1]{\lVert#1\rVert}
\microtypesetup{expansion=false}
\allowdisplaybreaks[2]
\definecolor{pine}{HTML}{00796F}
\definecolor{clay}{HTML}{B14B21}
\definecolor{nav}{HTML}{204571}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{27 December 2026}

\title[The cost of deterministic reconstruction]{Sharp rank bounds for deterministic reconstruction under every quadratic loss}
\hypersetup{pdftitle={Sharp rank bounds for deterministic reconstruction under every quadratic loss}}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={Sharp rank bounds for deterministic reconstruction under every quadratic loss}}
\begin{document}
\begin{abstract}
A collection of data matrices has $q$ output columns and a common rank budget $k$. A random reconstruction is chosen before the output loss. How many extra dimensions does one deterministic reconstruction need to match its expected error in every direction? The sharp worst-case order is $q^{3/2}$, independently of the number of matrices, the sample sizes and the budget. For $h$ populations of equal width $q\ge3$ using common projectors the sharp order is $h q^{3/2}$. For one population the same lower bound holds against a random fit minimizing its worst expected squared error on a unit contrast.

The upper bound reduces the fractional directions to the dimension of the symmetric matrices and rounds them one binary place at a time by principal compression. For the lower bound, split the edges of the complete bipartite graph into selected and omitted directions. Positive semidefiniteness forces a surplus of at least $n^{3/2}/2$ edges above half of the $n^2$ edges. Regular Hadamard matrices attain this surplus when $n$ is a power of four.
\end{abstract}
\maketitle
\setlength{\abovedisplayskip}{5pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{5pt plus 2pt minus 2pt}
\setlength{\abovedisplayshortskip}{1pt plus 2pt}
\setlength{\belowdisplayshortskip}{4pt plus 2pt}
\setlength{\textfloatsep}{11pt plus 2pt minus 2pt}
\setlength{\intextsep}{10pt plus 2pt minus 2pt}
\tableofcontents
\begin{center}\small\renewcommand{\arraystretch}{1.15}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{.24\textwidth}>{\raggedright\arraybackslash}X>{\raggedleft\arraybackslash}p{.145\textwidth}@{}}\toprule
\textbf{Setting} & \textbf{Conclusion} & \textbf{Proof}\\ \midrule
All quadratic losses & Deterministic overhead of order $q^{3/2}$ & \ref{thm:main}\\
Bipartite contrasts & Sharp surplus for infinitely many dimensions & \ref{thm:graph}\\
Fractional vectors & One-sided rounding in the order of quadratic forms & \ref{thm:round}\\
Several populations & Sharp dependence on population count and common width & \ref{prop:multiple}, \ref{many}\\
\bottomrule\end{tabularx}\end{center}

\section{A loss chosen after the fit}
A measuring system assigns each row to a cell. Within a cell, a reconstruction uses a fixed set of regressors and a number of additional directions. The cost of an additional direction is one, wherever it is used. A common budget may be distributed among cells in any way. The question concerns one fixed partition, which can itself be the outcome of an earlier measurement design.

Let $Y_i\in\R^{m_i\times q}$, $1\le i\le s$. For a given matrix $H_i$ with $m_i$ rows allow
\[
 \widehat Y_i=H_iB_i+L_i,\qquad
 \sum_i\rank L_i\le k,\qquad
 Q=\sum_i(Y_i-\widehat Y_i)\tp(Y_i-\widehat Y_i).
\]
The choice of $B_i,L_i$ may use all the answers. With a column of ones in $H_i$ this is the best approximation in an affine space in each cell. Allowing no columns in $H_i$ gives the linear case.

A random plan obeys the budget at every outcome. Its matrix of expected squared errors is $\E Q$. A deterministic plan matches it simultaneously for all losses $\tr(WQ)$, $W\succeq0$, precisely when $Q_{\rm det}\preceq\E Q$. The user knows the distribution of the random plan when choosing $W$. A user who sees the realized plan before choosing the loss has a different problem.

\begin{theorem}\label{thm:main}
Let $a(q)$ be the least integer such that every random plan of finite second moment as above admits a matching deterministic plan of budget $k+a(q)$, uniformly over the data and $k$. Then
\[
 a(q)=\Theta(q^{3/2}).
\]
In particular, writing $D=q(q+1)/2$, one may use $2\sqrt{qD}+2$ extra directions, rounded up. For $q=2n-1$ and $n$ even, at least $n^{3/2}/2$ extra directions can be required. The lower bound still holds if the random plan must minimize $\lambda_{\max}(\E Q)$ and the deterministic plan need only match this optimum.
\end{theorem}

The proof separates a geometric rounding statement from a construction with one-dimensional cells. The use of a principal submatrix below is a special case of the barrier method in Ravichandran~\cite{Rav}. Spectral rounding arises more generally in network design~\cite{LZ}. Here the final matrix inequality has no multiplicative slack and the cost is an additive number of directions.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small,x=1cm,y=1cm]
\foreach \i in {0,...,3}{
 \foreach \j in {0,...,3}{
  \ifnum\i=\j
  \draw[clay,densely dashed,thick] (0,3.4-\i)--(3.25,3.4-\j);
  \else
  \draw[nav,thick] (0,3.4-\i)--(3.25,3.4-\j);
  \fi
 }
}
\foreach \i in {0,...,3}{
 \fill[nav] (0,3.4-\i) circle (2.6pt);
 \fill[nav] (3.25,3.4-\i) circle (2.6pt);
}
\node at (1.6,-.25) {$12$ selected edges};
\foreach \i in {0,...,3}{
 \foreach \j in {0,...,3}{
  \ifnum\i=\j
   \fill[clay!14] (4.75+.82*\i,2.70-.82*\j) rectangle ++(.79,.79);
   \node[clay] at (5.145+.82*\i,3.095-.82*\j) {$-$};
  \else
   \fill[nav!13] (4.75+.82*\i,2.70-.82*\j) rectangle ++(.79,.79);
   \node[nav] at (5.145+.82*\i,3.095-.82*\j) {$+$};
  \fi
 }
}
\node at (6.38,-.25) {$S=J_4-2I_4$};
\node[anchor=west] at (8.65,3.1) {Half budget $=8$};
\node[anchor=west] at (8.65,2.22) {Surplus $=4$};
\node[anchor=west] at (8.65,1.34) {$SS^\top=4I_4$};
\node[anchor=west] at (8.65,.46) {$S\mathbf1=2\mathbf1$};
\end{tikzpicture}
\caption{For $n=4$ the omitted edges are a perfect matching. Each side has degree surplus one at every vertex. The singular values of the signed incidence table make the Schur bound an equality. Tensor powers repeat both equalities.}
\label{fig:four}
\end{figure}

\section{A graph in which every vertex needs a surplus}
For the complete bipartite graph on parts of size $n$, put $v_{ij}=e_i-e_{n+j}$ and let $L=\sum_{ij}v_{ij}v_{ij}\tp$. For a subset $S$ of the edges write $L_S$ for the corresponding sum.

\begin{theorem}\label{thm:graph}
If $L_S\succeq L/2$, then
\[
 |S|\ge n^2/2+n^{3/2}/2.
\]
Equality holds if and only if the sign matrix with positive entries on $S$ and negative entries elsewhere is a Hadamard matrix with row and column sums $\sqrt n$. In particular equality is attained for $n=4^a$, $a\ge1$.
\end{theorem}
\begin{proof}
Let $A$ be the zero-one table of selected edges, $J$ the all-ones matrix and $B=A-J/2$. Let $d_i,e_j$ be the row and column sums of $B$ and write $t=\sum_i d_i=\sum_j e_j$. The required condition is
\[
 \begin{pmatrix}
 \diag(d)&-B\\-B\tp&\diag(e)
 \end{pmatrix}\succeq0.
\]
Every diagonal entry is positive, since a zero diagonal of a positive semidefinite matrix forces the whole row to vanish. Minimize the quadratic form in its second vector and test on the $i$th coordinate in the first. This gives
\[
 d_i\ge\sum_j B_{ij}^2/e_j=\tfrac14\sum_j e_j^{-1}
      \ge n^2/(4t).
\]
Summing gives $t^2\ge n^3/4$. Equality forces both sets of surpluses to be constant, equal to $\sqrt n/2$. The Schur difference is positive semidefinite with zero diagonal, hence zero. Thus $(2B)(2B)\tp=nI$. The converse follows from the same calculation. The matrix in Figure~\ref{fig:four} has the required properties, which multiply under tensor product.
\end{proof}

\begin{proof}[Lower bound in Theorem~\ref{thm:main}]
The common perpendicular to the edge vectors consists of constants. Identify its orthogonal complement isometrically with $\R^{2n-1}$ and put $u_{ij}=L^{-1/2}v_{ij}$ there. The vectors satisfy
\[
 \sum_{ij}u_{ij}u_{ij}\tp=I,\qquad
 \norm{u_{ij}}^2=(2n-1)/n^2.
\]
The second equality follows by permutations of the two parts and taking traces. Give every edge one cell whose matrix is the single row $u_{ij}\tp$, with no regressors. Equivalently, if an intercept is required take two opposite rows divided by $\sqrt2$ and centre. A rank-one fit recovers the cell completely, and a zero-rank fit costs at least $u_{ij}u_{ij}\tp$.

Take a uniform half of all edges. Its expected residual is $I/2$. Every half-budget plan has residual trace at least $(2n-1)/2$ by equal norms. Therefore this random plan is optimal even for the largest eigenvalue. Matching that eigenvalue requires residual at most $I/2$. Replacing each nonzero-rank cell by a fit with zero error can only help. Congruence by $L^{1/2}$ gives $L_S\succeq L/2$ and the preceding theorem applies. For general large $q$ take the largest even $n$ with $2n-1\le q$ and pad by zero coordinates. Restricting to the original coordinates retains the trace lower bound and the required price.
\end{proof}

\section{One-sided rounding of positive rank-one matrices}
The upper bound starts with a half selection. The norm in this section is the Euclidean operator norm for matrices.

\begin{lemma}\label{lem:half}
For $m$ vectors $v_i$ spanning a space of dimension $r$, there is a set $T$ of at least $m/2-\sqrt{mr}-1$ indices such that
\[
 \sum_{i\in T} v_i v_i\tp\preceq\tfrac12\sum_{i=1}^m v_i v_i\tp .
\]
\end{lemma}
\begin{proof}
The cases $r=0$ and $r\ge m/2$ are immediate. Whiten by the inverse square root of the full sum on its range and let $U$ have the whitened vectors as columns. Then $P=U\tp U$ is a rank-$r$ projection. It suffices to find a principal submatrix of norm at most $1/2$, since $U_T U_T\tp$ and $U_T\tp U_T$ share their positive eigenvalues.

For a current principal matrix $A$ and $b>\lambda_{\max}(A)$ write $\Phi_A(b)=\tr(bI-A)^{-1}$. Fix an initial bound $F\ge\Phi_A(b)$. We can delete one row and column and reduce $b$ by $1/F$, keeping the same bound, whenever at least two rows remain before deletion. Put $c=b-1/F$. Then $c>\lambda_{\max}(A)$ since the sum in $\Phi_A(b)$ strictly exceeds its largest term. For $p(x)=\det(xI-A)$ the principal deletion polynomials $p_i$ sum to $p'$ by determinant differentiation. With positive weights $p_i(c)$ the mean of $p_i'(c)/p_i(c)$ is
\[
 \frac{p''(c)}{p'(c)}
   =\sum_j y_j-\frac{\sum_j y_j^2}{\sum_j y_j},
 \quad y_j=(c-\lambda_j)^{-1}.
\]
Put $x_j=(b-\lambda_j)^{-1}$ for the same eigenvalues. The ratio $y_j/x_j=1+y_j/F$ increases with $y_j$. Thus the $y$-weighted mean of $y$ dominates the $x$-weighted mean, by expanding the difference into pair terms. Since $\sum x_j\le F$,
\[
 \sum(y_j-x_j)=F^{-1}\sum x_j y_j
 \le \frac{\sum y_j^2}{\sum y_j}.
\]
At least one deletion has potential at most $F$. The Rayleigh principle keeps the new eigenvalues below $c$.

Start at $b=1+s$ with $F=r/s+(m-r)/(1+s)$. To reach $1/2$ takes at most $\lceil(b-1/2)F\rceil$ deletions. If this number reaches $m$, use the empty set. Otherwise put $t=s/(1+s)=\sqrt{r/(m-r)}$. Direct substitution gives
\[
 (b-1/2)F=m/2+\tfrac12\{r/t+(m-r)t\}
              =m/2+\sqrt{r(m-r)}.
\]
This proves the stated estimate.
\end{proof}

\begin{theorem}\label{thm:round}
Given vectors $v_i\in\R^q$ and fractions $0\le x_i\le1$ with $m$ strictly fractional entries, there are bits $z_i$ such that
\[
 \sum_i z_i v_i v_i\tp\succeq \sum_i x_i v_i v_i\tp,\qquad
 \sum_i z_i\le\sum_i x_i+2\sqrt{qm}+2.
\]
Integral entries are unchanged.
\end{theorem}
\begin{proof}
Round the fractional entries upwards to multiples of $2^{-K}$ for any integer $K\ge1$. At denominator $2^j$, take the indices with odd numerator. On this set choose $T$ as in Lemma~\ref{lem:half}. Decrease the entries of $T$ by $2^{-j}$ and increase the other odd entries by the same amount. They remain in the unit interval and have even numerators. The matrix sum only increases. The cost increases by at most $2^{-j}(2\sqrt{qm}+2)$. Summing over $j=K,\ldots,1$ gives an overhead at most $2\sqrt{qm}+2+m2^{-K}$ including initial rounding. Some bit vector recurs along a sequence $K\to\infty$, which removes the last term.
\end{proof}

\section{Removing all dependence on the number of cells}
\begin{proof}[Upper bound in Theorem~\ref{thm:main}]
Let $P_i$ project onto the columns of $H_i$, and let $Z_i=(I-P_i)Y_i$. In each realized fit absorb the component of $L_i$ in the regressor space there. Project the remaining data onto the columns of $(I-P_i)L_i$. Both operations reduce the residual in matrix order by orthogonality, without increasing the rank. Thus there are orthogonal projectors $U_i$ with $\sum_i\tr U_i\le k$ and residual
$\sum_i Z_i\tp(I-U_i)Z_i$ dominated by the initial one.

Write $X_i=\E U_i$ and diagonalize each $X_i$ on the regressor complement. For each eigenvalue $x_j$ with unit vector $w_j$ in cell $i$, put $v_j=Z_i\tp w_j$. The expected captured Gram matrix is $\sum_j x_j v_jv_j\tp$. If more than $D$ entries are fractional, their rank-one matrices are linearly dependent. Move the fractional entries along a dependence in the sign that does not increase their sum until one reaches an endpoint. This preserves the captured Gram matrix. Iterate to at most $D$ fractional entries.

In fact $D$ can be replaced throughout this argument by the dimension of the span of the matrices $v_jv_j\tp$. Apply Theorem~\ref{thm:round}. In each cell select the eigenvectors with bit one. Their orthogonal projector realizes the rounded capture, proving the assertion.
\end{proof}

\section{Several populations and one common choice}
In some designs the same retained features have to serve several calibration populations. For example one matrix may record illumination changes and a second matrix the corresponding changes of a fitted response. A price on the first matrix can be unrelated to the price on the second. Keeping the two within-population Grams may then require fewer equations than keeping every cross term.

\begin{proposition}\label{prop:multiple}
Suppose $h$ populations use the very same random projectors and have cell data matrices $Z_{i,a}$ with the same row counts within each cell and output dimensions $q_a$. The regressors have already been removed in a common row space. A deterministic choice matching the expected error matrix for every population needs at most
\[
 k+2\sqrt{\Big(\sum_a q_a\Big)\Big(\sum_a q_a(q_a+1)/2\Big)}+2
\]
directions, rounded up.
\end{proposition}
\begin{proof}
In the dependence step preserve each population's captured matrix, costing at most $\sum_a q_a(q_a+1)/2$ equations. For the rounding step concatenate the vectors $Z_{i,a}\tp w_j$ over populations. The matrix domination for these concatenated vectors gives each diagonal block inequality. The earlier dependence step need not preserve the off-diagonal blocks.
\end{proof}

For $h$ populations of equal width $q$ the overhead bound is $2hq\sqrt{(q+1)/2}+2$. Treating all $hq$ outputs as a single matrix would give $2hq\sqrt{(hq+1)/2}+2$. The saving comes from preserving fewer quantities during the dependence step, even though all the outputs enter the final rounding together.

The last statement applies to several scenarios on a common partition. It requires shared coefficient directions on the row side. It gives no control on the cost of replacing a randomized choice among different measurement trees by a single tree.

\begin{theorem}\label{many}
For arbitrary $q_a\ge3$ let $n_a$ be the largest even integer with $2n_a-1\le q_a$. Some common random choices require at least $\frac12\sum_a n_a^{3/2}$ additional directions for deterministic matching. Thus for $h$ populations of common width $q\ge3$ the worst cost above budget is $\Theta(hq^{3/2})$, with absolute constants. More generally the order is $\sum_a q_a^{3/2}$ when the ratio of the largest to smallest width is bounded.
\end{theorem}
\begin{proof}
Give population $a$ its own set of $n_a^2$ one-row cells carrying the normalized edges from the proof of Theorem~\ref{thm:main}, padded by zeros. On these cells all other populations have zero data. Retain a uniform half of each set, using common scalar projectors with total rank $\sum_a n_a^2/2$ in every outcome. Matching population $a$ imposes $L_{S_a}\succeq L_a/2$ within its own cells. By Theorem~\ref{thm:graph} the surpluses add since the cells are disjoint. Proposition~\ref{prop:multiple} gives the upper bounds.
\end{proof}

\newpage
\subsection*{A question}
What is the sharp asymptotic constant in $a(q)/q^{3/2}$? The two-part construction gives a lower limit of at least $1/(4\sqrt2)$. The compression argument gives an upper limit of at most $\sqrt2$. Determining whether two-part frames are extremal would distinguish the cost of half selection from that of general fractional weights.

\section*{Acknowledgment}
AI assistance contributed to the mathematical analysis, drafting and revision of this paper.


\begin{thebibliography}{9}
\bibitem{LZ} L. C. Lau and H. Zhou, \emph{A spectral approach to network design}, \href{https://arxiv.org/abs/2003.07810}{arXiv:2003.07810}.
\bibitem{Rav} M. Ravichandran, \emph{Principal submatrices, restricted invertibility and a quantitative Gauss--Lucas theorem}, \href{https://arxiv.org/abs/1609.04187}{arXiv:1609.04187}.
\end{thebibliography}
\end{document}